\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\newtheorem*{mainthm}{Theorem}
\kiwititle{Higher generic rigidity of homology spheres}{Higher generic rigidity of homology spheres with small missing faces}
\kiwiauthor
\date{January 3, 2027}
\subjclass[2020]{Primary 52C25; Secondary 05E45, 13F55}
\keywords{Infinitesimal rigidity, missing face, homology sphere, face ring, flag complex}

\begin{document}
\begin{abstract}
Let $d\ge5$. If every missing face of a simplicial mod-two homology $(d-1)$-sphere has at most three vertices, its graph is generically infinitesimally rigid in $\mathbb R^{d+1}$. This proves the flag-sphere rigidity conjecture of Chudnovsky and Nevo and gives $g_2\ge g_1$ even when missing triangles are allowed. The key case is dimension four, where we prove a two-form injectivity lemma by differentiating spectral projectors on a moving subspace.
\end{abstract}
\maketitle

\section*{Introduction}

A generic realization of a graph may acquire new infinitesimal
motions when we add one ambient dimension. For a triangulated
sphere, can the absence of large missing faces prevent this? We
show that forbidding minimal nonfaces with four or more vertices
suffices once the sphere has dimension at least four. The first
case is decisive. It amounts to controlling two linear forms
simultaneously in an Artinian reduction of the face ring.

\begin{mainthm} Let $d\ge5$, and let $\Delta$ be a simplicial $(d-1)$-dimensional $\mathbb F_2$-homology sphere. Assume every missing face has at most three vertices. Then its graph is generically infinitesimally rigid in $\mathbb R^{d+1}$. In particular
\[
 f_1\ \ge\ (d+1)f_0-\binom{d+2}{2},
 \qquad\text{equivalently}\qquad g_2\ge g_1.
\]
\end{mainthm}
Here the homology-sphere condition includes the conditions on links. A missing face is an inclusion-minimal nonface. This includes ordinary triangulations of spheres, and the hypothesis holds in particular for every flag sphere.

For flag spheres this proves the rigidity conjecture of Chudnovsky and Nevo~\cite[Conjecture 3.1]{ref1}. As they note, the assertion fails below $d=5$. The stronger flag edge bound
\[
 \gamma_2\ge0,\qquad\text{equivalently}\qquad
 f_1\ge(2d-3)f_0-2d(d-2),
\]
follows for $d=5$ from work of Davis and Okun via Gal~\cite[Corollary 2.2.3]{Gal}. Choi's preprint of 12 December 2026 gives it for flag $\mathbb F_2$-homology spheres in every dimension~\cite[Theorem 1.2]{Choi}. An edge count alone does not give rigidity.

Allowing missing triangles, our inequality for $d=5$ gives $g_2\ge f_0-6$. Together with the known $f_0\ge8$ this settles $HS(2,4)$, the first open case identified by Nevo~\cite[Conjecture 1.5]{Nevo}. Novik and Zheng~\cite[Theorem 4.7]{ref2} obtained a line of slope $2/5$ through $(8,2)$ in the $(f_0,g_2)$-plane. For $d\ge6$ Nevo's conjecture asks for more, already $g_2\ge g_1+1$ at $d=6$.

We extend the reduction of Chudnovsky and Nevo for flag spheres using the cone and gluing lemmas~\cite{Kalai}. In dimension four we use characteristic-zero anisotropy due to Karu and Xiao~\cite{ref3}, extending the characteristic-two result of Papadakis and Petrotou~\cite{PP}. The bound of three on missing faces lets each relation fit into the three free slots in the first prolongation argument.
To handle a potentially nonsurjective multiplication map we compress an operator to the sum of two moving subspaces and differentiate its spectral projectors in \emph{both} linear forms.

\section{Algebraic statement and prolongation}

Let $A$ be a standard graded commutative Artinian Gorenstein algebra of socle degree $5$ over a field $k$ of characteristic zero. Write $T=A_1$, $R=A_2$, and $\deg:A_5\longrightarrow k$ for a socle identification. Assume:

\begin{itemize}
\item the ideal of $A$ in $\operatorname{Sym}(T)$ is generated in degrees at most three;
\item for a generic linear form $\ell$, the form $a\mapsto\deg(\ell a^2)$ on $R$ is anisotropic over the field with the indeterminate coefficients of $\ell$ adjoined.
\end{itemize}

Take two generic linear forms $\ell,z$ with jointly independent indeterminate coordinates in a fixed basis of $T$. Extend scalars throughout to the resulting rational function field $K$. Anisotropy persists on adjoining the extra indeterminates: a nonzero polynomial vector representing zero would give one over the smaller infinite field by specialization.

\subsection*{Algebraic lemma} With $y$ allowed coefficients in $K$, we have
\[
 \{y\in T: zy\in \ell T\} = K\ell.                         \tag{1}
\]

We first record the following consequences of the degree bound on generators, valid over field extensions.

\begin{enumerate}
\item If $f:T\to R$ is linear with $x f(t)=t f(x)$ for all $x,t\in T$, then $f(t)=t u$ for some fixed $u\in T$.
\item If $b:T\to T$ is linear with $x b(t)=t b(x)$ for all $x,t\in T$, then $b$ is scalar.
\end{enumerate}

For the first assertion the four-linear function $\deg(f(t)x_1x_2x_3)$ is symmetric in all slots. It factors through $A_4$: each generating relation can be put in the three slots outside $f$. By perfect pairing it therefore equals $\deg(u t x_1x_2x_3)$ for some $u$, and the pairing of $A_2,A_3$ gives the result. For the second assertion use the five-linear function $\deg(b(t)x_1x_2x_3x_4)$ in exactly the same way, now obtaining a functional on $A_5$.

\section{A moving invariant subspace}

Use the nondegenerate symmetric pairing
\[
 (a,b)_\ell=\deg(\ell a b)\quad(a,b\in R).
\]
Multiplication $\ell:R\to A_3$ is injective since $\ell a=0$ forces $\deg(\ell a^2)=0$, hence $a=0$ by anisotropy. It is an isomorphism by equality of the dimensions in the perfect pairing. Also $\ell:T\to R$ is injective: if $\ell x=0$ then $\ell(x t)=0$ for all $t$, so $xT=0$ and $x=0$. Write $M_x:R\to R$ for multiplication by $x$ followed by the inverse of $\ell:R\to A_3$. This operator is self-adjoint since $(M_x a,b)_\ell=\deg(x a b)$. In particular
\[
 M_x(\ell t)=xt,\qquad M_x(st)=M_s(xt) \quad(x,s,t\in T).
\]

Fix any $y$ in the left-hand side of (1), with coefficients in $K$, and choose $w$ with $zy=\ell w$. Put
\[
 J=\ell T+zT\ \subset R.
\]
Differentiate $zy=\ell w$ with respect to $z$ in an arbitrary constant direction $t$. This gives $t y\in J$. Differentiating in $\ell$ similarly gives $t w\in J$. Thus $M_y$ preserves $J$, since
\[
 M_y(\ell t)=y t,\qquad M_y(z t)=w t.
\]
Anisotropy over $K$ ensures that $J$ is nondegenerate, so $R=J\perp J^\perp$ and $M_y$ preserves both summands.

For $x,t\in T$ write $C(x,t)=[M_x,M_t]$. It is skew-adjoint and kills $\ell T$ since $M_x(tu)=M_t(xu)$. The Jacobi identity applied to $\ell z$ gives
\[
 C(x,y)(tz)+C(y,t)(xz)+C(t,x)(yz)=0;
\]
indeed the terms with the commutator applied first vanish. The last displayed term vanishes as well since $yz\in\ell T$. Consequently
\[
 (C(x,y)(tz),uz)_\ell
\]
is symmetric in $x,t$ and skew in $t,u$. Such a trilinear form is zero (the two braid words for the transposition of $x,u$ give opposite signs). Together with $C(x,y)(\ell T)=0$, this proves
\[
 (C(x,y)J,J)_\ell=0\qquad\text{for every }x\in T.              \tag{2}
\]
No assertion that $J=R$ is needed.

The restriction $M_y|_J$ is semisimple. In fact, if its minimal polynomial over $K$ had repeated factors, the product of its distinct monic irreducible factors evaluated on the restriction would be a nonzero nilpotent self-adjoint operator. A suitable power would be nonzero with square zero, giving an isotropic vector in its image. This contradicts anisotropy. Characteristic zero gives separability.

Pass to a finite splitting field $K'$ for this polynomial. Nondegeneracy of $J$ and of $R$ persists; no anisotropy over $K'$ is required. Decompose $J$ orthogonally into eigenspaces $J_i$ of $M_y|_J$ for its \emph{distinct} eigenvalues $\lambda_i$. By (2),
\[
 (M_x J_i,J_j)_\ell=0\qquad(i\ne j,\ x\in T),                \tag{3}
\]
as multiplying the pairing by $\lambda_i-\lambda_j$ gives the corresponding commutator pairing. Each $J_i$ is nondegenerate. Let $P$ denote the orthogonal projector onto any one of these spaces, extended by zero on $J^\perp$. It commutes with $M_y$ on all of $R$.

\section{Differentiating the projector}

Work in fixed bases of the original algebra. The coordinate derivations in $\ell$ and $z$ extend uniquely to $K'$ since this is a finite separable extension. They still commute, since their commutators are derivations vanishing on $K$. All projector and operator identities below are identities over this function field. In particular $y,w$, the subspace $J$ and the eigenspaces are allowed to vary; we do \emph{not} differentiate with a fixed eigenspace decomposition.

For any one such derivative $D$ we claim
\[
 ((DP)J,J)_\ell=0.                                        \tag{4}
\]
By differentiating $\ell M_y a=y a$ for constant $a$ one gets
\[
 DM_y=M_{Dy}-M_{D\ell}M_y .
\]
Hence $DM_y$ has zero pairing between distinct $J_i,J_j$ by (3). Differentiate the operator identity $M_yP=PM_y$ before pairing with vectors. Its $(J_i,J_j)$ pairing for $i\ne j$ now gives zero for the pairing of $DP$ between these spaces, since the factor multiplying it is a nonzero eigenvalue difference. Within one eigenspace use $P(DP)P=0$ and $(1-P)(DP)(1-P)=0$, obtained by differentiating $P^2=P$. This proves (4), including when an eigenvalue also occurs on $J^\perp$.

For constant $x,t\in T$ put
\[
 q(x,t)=(P(\ell x),\ell t)_\ell .
\]
Every $z$-derivative of this scalar is zero by (4). On the other hand, with $\partial_{\ell,u}$ denoting the $\ell$-derivative in a constant direction $u\in T$, we have
\[
 \begin{aligned}
 \partial_{\ell,u}q(x,t)
   &= \deg\big(u\,P(\ell x)\,\ell t\big)
       +(P(ux),\ell t)_\ell +(P(\ell x),ut)_\ell\\
   &=3(P(\ell x),ut)_\ell .
 \end{aligned}\tag{5}
\]
The term involving $\partial_{\ell,u}P$ drops out by (4). The first and third terms agree directly. For the middle term, $ux=M_u(\ell x)$ and
\[
 (P M_u a,b)_\ell=(M_u P a,b)_\ell\qquad(a,b\in J)
\]
by (3), which suffices by self-adjointness of $M_u$.

Taking a $z$-derivative in (5) gives zero on the left by commutation of derivatives. Since the products $ut$ span $R$ and the pairing is nondegenerate and independent of $z$, we conclude
\[
 D_z\big(P(\ell x)\big)=0                                 \tag{6}
\]
for every coordinate derivative in $z$. This conclusion concerns the vectors themselves, not just their pairings with $\ell T$.

Write $f(x)=P(\ell x)$. By (3), the vector
\[
 b=M_x f(t)-M_t f(x)
\]
is orthogonal to $J$: in pairing against $J$ one can move $P$ past $M_x,M_t$, and $M_x(\ell t)=M_t(\ell x)$. In particular $(b,zu)_\ell=0$ for every constant $u$. By (6), $b$ is killed by the $z$-derivatives, so differentiation in the constant $z$-direction $a$ gives $(b,au)_\ell=0$. The products span, hence $b=0$.

Thus $x f(t)=t f(x)$, so §1 gives $f(t)=t u_0$ for some $u_0\in T$. Taking $t=\ell$ gives $P(\ell^2)=\ell u_0$. We now show that $u_0$ is a multiple of $\ell$.

Indeed all $z$-derivatives also kill $u_0$ by (6) and injectivity of multiplication by $\ell$ on $T$. For a constant $a\in T$, differentiate $f(x)=x u_0$ in the $\ell$-direction $a$. By (4) and the same commutation in pairings as in (5),
\[
 x\,\partial_{\ell,a}u_0
   =(\partial_{\ell,a}P)(\ell x)+P(ax)
   \ \equiv\ M_a P(\ell x)=M_a(xu_0) \pmod{J^\perp}.
\]
Both extreme terms are killed by all $z$-derivatives. As before, pairing their difference with $zt$ and differentiating in $z$ makes this an actual equality. Multiply by $\ell$ to obtain
\[
 x\big(\ell\,\partial_{\ell,a}u_0-a u_0\big)=0\qquad(x\in T).
\]
Perfect pairing and generation in degree one imply $\ell\,\partial_{\ell,a}u_0=a u_0$. Extend $a\mapsto\partial_{\ell,a}u_0$ from a constant basis as a $K'$-linear map $b:T\to T$. Then $\ell(xb(a)-a b(x))=0$, so $xb(a)=a b(x)$ by injectivity on $R$. The second assertion of §1 makes $b$ scalar; thus $u_0$ is a scalar multiple of $\ell$.

We have proved that $P$ acts on $\ell T$ as a scalar, necessarily zero or one. If zero, then $P$ kills $zT=M_z(\ell T)$ too by (3) and nondegeneracy of $J$; this is impossible for a nonzero eigenspace of the restriction. Hence every eigenspace projector acts as identity on $\ell T$, so there can only be one. Therefore $M_y|_J$ is scalar. Evaluating on $\ell^2$ gives $y\ell\in K'\ell^2$, so $y\in K\ell$. This proves (1).

\section{The face ring and the rigidity matrix}

There are at least $d+2$ vertices, since the only $(d-1)$-sphere on $d+1$ vertices is a simplex boundary, excluded here. Take $d=5$, and let $n=f_0$. Work in the Stanley–Reisner ring of $\Delta$ over the rational function field $k$ over $\mathbb Q$ in the coefficients of five independent generic linear forms $\theta_1,\ldots,\theta_5$. Take $A$ to be its quotient by those forms. An $\mathbb F_2$-homology sphere is also a rational homology sphere, so the face-ring theorem~\cite[Chapter II]{Stanley} gives a regular sequence and an Artinian Gorenstein reduction of socle degree five (see also Novik–Zheng, §2~\cite{ref2}). Eliminating the five linear forms leaves defining relations of degrees at most three, since the original ideal is generated by the squarefree monomials of the missing faces.

The required anisotropy is Karu–Xiao, Theorems 1.2–1.3, pp. 2–3~\cite{ref3}, in degree two, with $n$ \emph{in their dimension notation} equal to $5$. Their form uses the sum of the variables. This suffices for a generic $\ell$: for $\ell=\sum c_i X_i$ with independent indeterminates $c_i$, rescale the variables to $c_i X_i$. The monomial ideal is unchanged; the new parameter coefficients together with the $c_i$ are still algebraically independent and generate the same field. The sum-of-variables case, extended by the $c_i$, applies. A change in socle identification only rescales the form. Equivalently one can use generic coordinates of $\ell$ in $T$ since these extend to coordinates in the unreduced degree-one space. The same scalar-extension convention permits a second generic form $z$.

It follows that all linear syzygies on the \emph{seven} generic linear forms
\[
 \theta_1,\ldots,\theta_5,\ell,z
\]
in the original face ring are Koszul, that is, given by skew matrices of constants over the coefficient field applied to the column of forms. Indeed, reducing a syzygy modulo the first five gives, after changing the sign of $w$, a relation $z y=\ell w$ in the notation of (1). Thus $y$ is a multiple of $\ell$, and $w$ is the same multiple of $z$. Subtract this Koszul relation, then use Koszul relations with the first five to remove the last two coefficients, which now lie in their linear span. The remaining syzygies are Koszul by regularity of the first five forms.

We now identify the syzygies with infinitesimal motions in dimension six. Scale the variables so that the first form is $\sum X_v$ and the others have columns $p_v\in\mathbb R^6$ at the vertices, with generic coordinates. This is the same generic change of variables as above; alternatively one can read the following matrix ranks over the corresponding function field. In a syzygy let the coefficients at $X_v$ of the last six multipliers form a vector $u_v$. Vanishing at $X_v^2$ forces the coefficient in the first multiplier to be $-p_v\cdot u_v$. Vanishing at $X_v X_w$ for every edge says exactly
\[
 (p_v-p_w)\cdot(u_v-u_w)=0.
\]
There are no further degree-two equations. The skew matrices on the seven forms give exactly $u_v=b+S p_v$ with $S$ skew-symmetric, the trivial infinitesimal motions. Dividing the six remaining coefficients at each vertex by the first gives $6n$ algebraically independent coordinates over $\mathbb Q$. Since rational minors decide the rank, the same rank holds for any such real placement. Thus the graph is generically $6$-rigid.

\section{Higher dimensions and the numerical conclusion}

Link formation preserves the size bound on missing faces: if $F$ is missing in a link, a minimal nonface in its union with the linking face must contain all of $F$. Induct on $d$. For $d>5$ the vertex links have graphs generically rigid in dimension $d$, hence their cones, the vertex stars, are generically rigid in dimension $d+1$. For the cone step place the apex at zero and the other points at $(p_i,1)$ for a rigid placement in dimension $d$. After fixing the apex by a translation the first $d$ components of the motions are trivial motions of that placement, and the apex edges determine the last component. These motions are restrictions of rotations in dimension $d+1$, proving rigidity at this placement and therefore generically.

Stars of adjacent vertices overlap on the two endpoints and the vertices of the edge link. That link has dimension $d-3$, so it has at least $d-1$ vertices. Hence the two trivial motions agree on $d+1$ affinely independent points in a generic placement in dimension $d+1$, and are equal: a skew matrix vanishing on a codimension-one subspace is zero. Connectivity now proves the assertion in every dimension claimed.

Counting the independent infinitesimal constraints gives $f_1\ge(d+1)f_0-\binom{d+2}{2}$ as asserted. For $d=5$ this is $f_1\ge6f_0-21$, or $g_2\ge f_0-6$. For $d=5$ equality is attained, for example, by the join of two triangle boundaries and a two-point sphere.

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
For $d\ge5$, the Lean theorem \texttt{sphere\_rigidity} in \texttt{KiwiLean.P26a.FaceRing} assumes the mod-two homology conditions on the complex and recursively on vertex links, and missing faces of at most three vertices. It proves rigidity for every placement in $\mathbb R^{d+1}$ with coordinates algebraically independent over $\mathbb Q$, the bound $f_0\ge d+2$ and both displayed edge and $g$-number conclusions of the theorem. The same namespace contains \texttt{flag\_rigidity} for the flag case.
Equation (1) is \texttt{algebraic\_lemma} in the namespace
\texttt{KiwiLean.P26a.PencilBridge.Based}. The development proves the face-ring and anisotropy inputs it needs. For $d=5$ it also checks the eight-vertex minimum and the example with $27$ edges and $g_2=g_1=2$.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/P26a-SCOPE.md}{formalization notes}
in the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/projects/rigidity-and-middle-stresses/RIGIDITY.md}{archived version}~\cite{Archive}
describe the original verification. The accompanying package contains 95 Lean source files, including two replay tools.

\kiwideclarations{Archive}{the theorems}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}


\begin{references}
\bibitem{ref1}
M.~Chudnovsky and E.~Nevo, Stable sets in flag spheres, \emph{European J. Combin.} \textbf{110} (2023), 103699. \doiref{10.1016/j.ejc.2023.103699}. Numbering follows \arxivref{2110.14394v2}.

\bibitem{ref2}
I.~Novik and H.~Zheng, Lower bounds on the $g$-numbers of spheres without large missing faces, \arxivref{2604.16905} (2026).

\bibitem{ref3}
K.~Karu and E.~Xiao, On the anisotropy theorem of Papadakis and Petrotou, \emph{Algebr. Comb.} \textbf{6} (2023), 1313--1330. \doiref{10.5802/alco.298}. Pages refer to \arxivref{2204.07758}.

\bibitem{Gal} Ś.~R.~Gal, Real root conjecture fails for five- and higher-dimensional spheres, \emph{Discrete Comput. Geom.} \textbf{34} (2005), 269--284. \arxivref{math/0501046}.

\bibitem{Choi} S.~Choi, Singer vanishing and Gal's conjecture, \arxivref{2612.19833v1} (2026).

\bibitem{Nevo} E.~Nevo, Remarks on missing faces and generalized lower bounds on face numbers, \emph{Electron. J. Combin.} \textbf{16}(2) (2009), \#R8. \doiref{10.37236/74}. \arxivref{0810.5487}.

\bibitem{Kalai} G.~Kalai, Rigidity and the lower bound theorem. I, \emph{Invent. Math.} \textbf{88} (1987), 125--151. \doiref{10.1007/BF01405094}.

\bibitem{Stanley} R.~P.~Stanley, \emph{Combinatorics and Commutative Algebra}, 2nd ed., Birkhäuser, 1996.

\bibitem{PP} S.~A.~Papadakis and V.~Petrotou, The characteristic 2 anisotropicity of simplicial spheres, \arxivref{2012.09815} (2020).

\bibitem{Archive}
A.~V\'azquez Velasco, \emph{kiwi-math-slopdrop},
version 3.0.0, Zenodo, 2026. \doiref{10.5281/zenodo.25792506}.
\end{references}
\end{document}